\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Simultaneous conjugacy for elliptic actions with metacyclic Weil image},pdfauthor={Haozun Huang},pdfsubject={Compact simple Lie groups and local Langlands parameters},pdfkeywords={Weil group, simultaneous conjugacy, Artin gamma factors, ellipticity, metacyclic groups}}
\DeclareMathOperator{\Spin}{Spin}
\DeclareMathOperator{\PU}{PU}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\SU}{SU}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\title{Simultaneous conjugacy for elliptic actions\\ with metacyclic Weil image}
\author{Haozun Huang\\[-1pt]\small\href{https://orcid.org/0009-0001-3656-0400}{ORCID 0009-0001-3656-0400}}
\date{3 January 2027 \quad $\cdot$ \quad Version 1.0.0}
\begin{document}
\maketitle
\begin{abstract}
Let $J$ be a simply connected compact simple Lie group and let $W_k$ be the Weil group of a nonarchimedean local field. Suppose that $W_k\times\mathrm{SU}(2)$ acts on $J$ with zero fixed Lie algebra and that the Weil action has a finite cyclic normal subgroup with cyclic quotient. We prove that a continuous cocycle is a coboundary if its restriction to $\langle w\rangle\times\mathrm{SU}(2)$ is a coboundary for each $w\in W_k$. The conjugating element in each test must work for the entire Deligne group. The proof resolves the component obstruction in centralizers of compact triples, including the exceptional types and triality. We deduce a comparison theorem for bounded parameters from twisted Artin gamma factors over the original field. Retaining the finite Weil image of the reference parameter removes a component obstruction that can persist for tests through the diagram group alone.
\end{abstract}
\noindent{\small\textit{MSC 2020.} 22E15, 11S37, 20G05.\quad
\textit{DOI.} \href{https://doi.org/10.5281/zenodo.25908325}{10.5281/zenodo.25908325}.}

\section{The comparison problem}\label{sec:intro}
Two homomorphisms into a compact Lie group can be conjugate at each element without being conjugate as maps. For local parameters one can test more. Fix a Weil element and ask for one change of coordinates identifying both that element and the whole Deligne group. The change of coordinates may still depend on the Weil element. We ask when it can be chosen once for all elements, over the given field and in the given simple factor.

Write $I_k\subset W_k$ for inertia, $D=\SU(2)$ and $L=W_k\times D$. An action $\alpha:L\to\Aut(J)$ is \emph{elliptic} if
$\operatorname{Lie}(J)^{\alpha(L)}=0$. Our convention for cocycles is
$z(xy)=z(x)\alpha(x)(z(y))$.

\begin{theorem}[Simultaneous conjugacy]\label{thm:comparison}
Let $J$ be compact, connected, simply connected and simple. Let $\alpha:L\to\Aut(J)$ be a continuous elliptic action. Suppose $\Gamma=\alpha(W_k)$ contains a finite cyclic normal subgroup $A$ with cyclic quotient $\Gamma/A$. For a continuous $J$-valued $\alpha$-cocycle $z$, suppose that for each $w\in W_k$ there is $g_w\in J$ such that
\[
 z(x)=g_w\alpha(x)(g_w)^{-1}
 \qquad (x\in\langle w\rangle\times D).
\]
Then some $g\in J$ satisfies $z(x)=g\alpha(x)(g)^{-1}$ for every $x\in L$.
\end{theorem}

In particular, finite cyclic inertia image suffices. The hypothesis concerns the image in $\Aut(J)$, not the image of a chosen lift to a central extension. Ellipticity forces $\Gamma$ to be finite under the stated cyclicity hypothesis (Section~\ref{sec:meta}). Even a noncyclic inertia group can occur. We give examples with image $C_3^2$ inside a triple centralizer in type $E_8$.

\paragraph{Application to local parameters.}
Let $\Omega$ act on $J$ by pinned diagram automorphisms. Two bounded parameters $\phi_i:L\to J\rtimes\Omega$ with the same projection to $\Omega$ differ by the cocycle $z(x)=\phi_2(x)\phi_1(x)^{-1}$ for $\alpha=\operatorname{Ad}(\phi_1)|_J$. We work in compact form throughout. Conjugacy by $J$ preserves the prescribed diagram action. Theorem~\ref{thm:weil} gives a way to obtain the simultaneous tests of Theorem~\ref{thm:comparison} from Artin factors. It uses the actual finite Weil image $Q$ of the first parameter in addition to its diagram projection. For tests through the diagram group alone, Section~\ref{sec:diagram} gives an exact criterion when $\Omega$ is abelian. A pair over $\mathbb Q_{13}$ distinguishes the two testing problems.

\paragraph{Relation to earlier results.}
In the comparison of local maps on the arithmetic tensor curve, OpenAI \cite[\S\S5--6]{X} formulates the residual problem and proves the component criterion for cyclic inertia. We recall this reduction in Section~\ref{sec:reduction}. The task here is to solve the component equations for every simple type under the hypotheses of Theorem~\ref{thm:comparison}. The hypotheses are local. Applying the result to two marked towers would first require the simultaneous local tests on a common factor. Nie \cite[Theorems~1.1 and~1.3]{Nie} obtains comparisons for towers under purity and visibility or preparation hypotheses. We do not establish these inputs for arbitrary towers.

The split converse problem and the compact cyclic kernel are treated by Nie \cite[Theorems~1.1, 9.1 and~11.1]{NieSplit} under distinct hypotheses. Section~\ref{sec:example} compares the two coprimality conditions with our $E_8$ example. In even spin groups Pullagurla \cite{Pull} studies residual classes and the number of simultaneous inputs, including the case of odd-order residual group and inner action. Our spin argument uses the cyclic normal subgroup and ellipticity. Chenevier and Gan \cite[Proposition~8.5]{CG} show why one cannot allow arbitrary finite Weil images. The order-sixteen unitary example of \cite{HH} fails ellipticity, as we check in Section~\ref{sec:unitary}.

\paragraph{Proof of Theorem~\ref{thm:comparison}.}
We first take $A=\alpha(I_k)$ cyclic. For inner type $A$, type $C$ and $G_2$, the strong acceptability argument of \cite[\S6, \texttt{local:inner} and \texttt{local:types}]{X} applies directly (see also \cite[\S2]{Yu}). Pull back to the group of pairs $(x,j)$ with $\alpha(x)=\operatorname{Int}(j)$. The two homomorphisms $(x,j)\mapsto j$ and $(x,j)\mapsto z(x)j$ are elementwise conjugate by the hypothesis. Take the closure of their paired image in $J\times J$. Conjugacy is closed, so strong acceptability applied to the two projections gives a common conjugator. Types $C$ and $G_2$ have no diagram automorphisms.

For the remaining cases we work in the centralizer of $D$. Sections~\ref{sec:eight} and~\ref{sec:six} isolate three exceptional centralizers. Sections~\ref{sec:triality}--\ref{sec:spin} treat triality, outer unitary actions and spin groups with a preserved vector node. The low ranks $\Spin(3)$, $\Spin(5)$ and $\Spin(6)$ are covered by the standard identifications. Section~\ref{sec:other} handles the remaining exceptional triples and records the integral root computations. Section~\ref{sec:meta} completes the proof for general $A$.

\section{Reduction to a component group}\label{sec:reduction}
We recall the reduction of \cite[\S6, \texttt{local:residual} and \texttt{local:elliptic}]{X}.
Write \(L=W_k\times D\) with \(D=\SU(2)\), and let \(J\) be compact, connected, simply connected, simple. Let \(\alpha:L\longrightarrow\Aut(J)\) be continuous, with \(\alpha(I_k)\) finite cyclic and \(\operatorname{Lie}(J)^{\alpha(L)}=0\). Let \(z:L\to J\) be a continuous cocycle with \(z(x)=g_w\alpha(x)(g_w)^{-1}\) for every \(x\in\langle w\rangle\times D\), for some \(g_w\in J\) for each \(w\in W_k\). Adjust the cocycle by the test at \(w=1\) to make it trivial on \(D\). Then \(z(W_k)\) and all the test conjugators lie in \(C=J^{\alpha(D)}\): the first assertion follows by comparing the cocycle law for \(wd=dw\), and the second follows directly by testing on \(D\). At a lift \(t\in I_k\) of a generator of its image, further adjust by its test conjugator in \(C\); now \(z(t)=1\). If \(i\in I_k\) acts trivially then its cyclic test gives \(z(i)=1\), even before this adjustment. Since powers of \(t\) represent all cosets of this kernel in $I_k$, the cocycle vanishes on the whole inertia. For a Frobenius lift \(F\), \(z(F)\) therefore lies in \(H=C^{\alpha(t)}\); compare the cocycle law at \(Fi=(FiF^{-1})F\). Frobenius normalizes \(H\); since \(W_k/I_k\cong\mathbb Z\), we need exactly one equation \(z(F)=h\alpha(F)(h)^{-1}\) in \(H\).
\paragraph{Component criterion.} This equation is solvable iff the equation induced in \(\pi_0H\) is solvable. The forward direction is immediate. In the other direction, use a lift \(h_1\in H\) of a component conjugator to adjust the cocycle again, so \(z(F)\in H^0\). On the compact connected Lie group \(H^0\), the twisted conjugacy orbit of \(1\) under \(b\mapsto b\alpha(F)(b)^{-1}\) is all of \(H^0\): its stabilizer has Lie algebra \(\operatorname{Lie}(J)^{\alpha(L)}=0\). Hence the orbit is open by the differential and translations, and closed by compactness. We may likewise use any connected Frobenius-stable subgroup of \(H\) containing the difference; its fixed Lie algebra is contained in the same zero space.

\section{Two exceptional centralizers in \texorpdfstring{\(E_8\)}{E8}}\label{sec:eight}
We use the characteristic-zero complex tables of Lawther--Testerman (LT) \cite{LT}, \S11, in the 15 September 2008 PDF. Their reductive centralizer equals the centralizer of the full \(\mathfrak{sl}_2\)-triple: an element fixing the nilpositive element and its cocharacter fixes the unique opposite element completing that triple. Passage to the compact form gives the compact centralizer used here. No graph automorphisms of \(E_8\) occur, and its center is trivial. The normalized problem on a row therefore compares honest homomorphisms \(\rho,\rho':W_k\to C\), with \(\rho'|_I=\rho|_I\); elementwise comparisons take place \emph{in \(C\)}. Write \(t\) for a generator of \(\rho(I)\) and \(f,f'\) for the two Frobenius images. Both carry \(t\) to \(t^u\), where \(u\) is a unit modulo its order. Put \(H=Z_C(t)\). We must conjugate \(f\) to \(f'\) in \(H\).

\subsection{Orbit 13, \texorpdfstring{\(D_4(a_1)\)}{D4(a1)} (LT p.~129)}
The connected part \(C_0\) is \(\Spin(8)\). Indeed each of the four displayed root subgroups is a single ambient root subgroup; its coroot in simply laced \(E_8\) is the corresponding ambient coroot. Their integer span is saturated in the \(E_8\) coroot lattice (gcd of the rank-four minors is one; the four columns and a runnable check are in \texttt{checks/root\_data.py}). It equals the full cocharacter lattice of this four-dimensional torus; alternatively, LT lists all three nontrivial outer fundamental weights among its actual modules, whose central characters jointly separate the full center of \(\Spin(8)\). The two indicated component generators interchange respectively outer nodes 3 and 4, and 1 and 4: restrict their two Weyl reflections on p.~129 to the four coroots. The toral factors and the specified \(g\) in the derived Levi fix \(Z(L)^0\) pointwise. Thus \(P=C/C_0=S_3\) acts by the full triality; no splitting assumption about \(C\to P\) is needed.

The group \(H\cap C_0\) is connected: it is the fixed group of conjugation by \(t\) on compact simply connected semisimple \(C_0\) (Steinberg's fixed-point connectedness theorem \cite[\S8]{St} for a semisimple automorphism; here \(t\) has finite order and characteristic is zero). Thus it suffices to match the two Frobenius components by conjugation in the image \(K\) of \(H\) in \(P\). Write \(s=\bar t\).
If \(s\) is a transposition, both Frobenius components centralize \(s\), and in its order-two centralizer distinct elements are not \(S_3\)-conjugate. If \(s\) is a 3-cycle, \(K=\langle s\rangle\). If the Frobenius action inverts \(s\), all three choices of Frobenius transposition are conjugate by \(s\). Otherwise the two Frobenius images are rotations; applying elementwise comparison to \(t^j f\) for a \(j\) making \(s^j\bar f=1\) forces \(\bar f'=\bar f\).
If \(s=1\), \(K\) is the stabilizer of the conjugacy class of \(t\) in \(C_0\) under the three-node symmetry. For a simply connected compact group the closed fundamental alcove parametrizes conjugacy classes uniquely. This \(S_3\) permutes three outer finite nodes and fixes the affine node and the middle node. Stabilizing the point is exactly preserving equality of its three permuted coordinates. Hence \(K\) is \(1\), an order-two subgroup, or \(S_3\), never just \(C_3\). Both Frobenius components normalize \(K\) (they carry \(t\) to a coprime power), and their difference belongs to \(K\). For \(K=1\) they agree. For \(K=C_2\) its normalizer is itself and its two elements are not \(S_3\)-conjugate. For \(K=S_3\) the local comparison at \(f\) gives the required conjugator component. Lifting that component to \(H\) and applying the connected reduction finishes the proof.

\subsection{Orbit 22, \texorpdfstring{\(D_4(a_1)A_2\)}{D4(a1)A2} (LT p.~136)}
Here \(C=\PU(3)\rtimes\langle\kappa\rangle\), with \(\kappa\) complex conjugation. Here are two checks against using the wrong cover. In the horizontal-plus-vertical coordinates of LT, require the two simple coroots to be annihilated by the six Levi simple roots and to pair with the two indicated restricted roots by the columns of the \(A_2\) Cartan matrix. The solutions are \((0,3,6,6,6,4,2;3)\) and \((6,9,12,9,6,4,2;6)\); their span has saturation index three. Each ambient root appearing linearly in the respective simple-root groups has the required pairings (same script). Independently the \(A_2\) weights listed on p.~136 are \(0,3\lambda_1,3\lambda_2,2\lambda_1+2\lambda_2,\lambda_1+\lambda_2\), all in its root lattice. In characteristic zero the positive-weight highest vectors of the triple, their lowerings, and the centralizer Lie algebra account for the entire ambient Lie algebra. The simply connected center therefore acts trivially on the faithful adjoint representation of \(E_8\). The component generator on p.~136 interchanges the simple coroots. Since \(\PU(3)\) is centerless and this action is outer, conjugation identifies \(C\) with \(\Aut(\PU(3))\).

Since \(f\) and \(f'\) are conjugate in \(C\), they have the same image in \(C/C_0\), so their difference belongs to \(H_{\rm in}=Z_{C_0}(t)\). If \(t\) is antiunitary projectively, \(H_{\rm in}\) is connected. Indeed for a representative antiunitary \(U\), a projectively commuting unitary \(X\) satisfies \(XUX^{-1}=\lambda U\); replacing \(X\) by \(\mu X\) with \(\mu^2=\lambda^{-1}\) makes it commute exactly. Decompose the unitary square \(U^2\) into eigenspaces. Nonreal conjugate eigenvalues occur in pairs carrying general unitary centralizers; \(-1\) has quaternionic centralizer (even complex dimension); \(+1\) gives \(O(r)\) for odd \(r\), since the total complex dimension is three. The scalar \(-1\) meets the nonidentity component of this one orthogonal factor. Quotienting the exact commutant by its scalar kernel therefore leaves a connected group.

Suppose \(t\) is unitary projectively. A lift of any unitary centralizer element carries a diagonal representative \(T\) to \(\lambda T\) for \(\lambda^3=1\). The strict unitary centralizer of \(T\) is connected, so the only disconnected possibility is the distinct triple of eigenvalues proportional to \(1,\omega,\omega^2\), \(\omega^3=1\), \(\omega\ne1\). In every connected case apply the connected reduction. In this last case put \(T=\operatorname{diag}(1,\omega,\omega^2)\). A projective unitary or antiunitary normalizing \(\langle t\rangle\) is represented by a diagonal matrix times the permutation of eigenlines indexed \(i\mapsto ai+b\) on \(\mathbb F_3\), followed by complex conjugation to the power \(\epsilon\). The relation on \(t\) determines \(a=(-1)^\epsilon u^{-1}\), hence \(a\) is identical for both Frobenii. The components of \(H\) are all the affine permutations with their parity of antiunitarity fixed by the slope (slope \(+1\): unitary; slope \(-1\): antiunitary). Each exists; the kernel is the connected diagonal torus.

If \(a=-1\), translations conjugate all offsets \(b\). If \(a=1\), the group \(H\) can interchange \(b=1,2\), so it suffices to distinguish zero from nonzero. For \(\epsilon=1\), the square for \(b=0\) is the identity projectively, whereas the square for \(b\ne0\) permutes three lines. For \(\epsilon=0\), a representative of each \(t^j f\) with \(b\ne0\) has zero trace, \(j=0,1,2\). No diagonal unitary \(\operatorname{diag}(x_0,x_1,x_2)\) has this property, since the three traces \(\sum_i\omega^{ji}x_i\) are its invertible three-point Fourier transform. Trace vanishing is unchanged by scalar multiples, conjugation, or complex conjugation. Thus the actual subgroup tests preclude different cases. Match Frobenius in components of \(H\) and conclude by the connected reduction. In particular the projective clock/shift ambiguity is not being dismissed by treating its centralizer as connected.

\section{The exceptional torus normalizer in \texorpdfstring{\(E_6\)}{E6}}\label{sec:six}
We prove the reduction for LT \S11, orbit 11, \(D_4(a_1)\), p.~85, including all diagram actions of the Weil group. Write \(C=T\cdot P\) (an extension, not presupposed split), \(P=S_3\). The \((\mu,\nu)\) parametrization on that page is faithful in the simply connected ambient group: the two cocharacters have rank-two minors with gcd one. For clarity, LT \S9 quotes components in the adjoint group. Here the ambient simply connected center \(\mu_3\) is already in \(T\): the difference of the two cocharacters is \(\gamma=(-2,-1,0,1,2;0)\) up to sign in the cited convention. Its value on a primitive cube root is nontrivial (not all coordinates vanish modulo three), and the Cartan matrix annihilates it modulo three. Thus all ambient simple roots are trivial on that value. It is central of order three, so passage to the adjoint group does not discard a component in this orbit. On the cocharacters in this basis, the two component generators are
\[
 A=\begin{pmatrix}-1&1\\0&1\end{pmatrix},\qquad B=\begin{pmatrix}0&-1\\-1&0\end{pmatrix}.
\]
This follows by applying the Weyl representatives in the table to its cocharacters; the unipotent and toral factors for \(g\) centralize \(Z(L)^0\). On the three character rows \((0,1),(-1,0),(1,-1)\) these act as transpositions; the rows add to zero and the first two are an integral basis. Thus \(T\) is the product-one diagonal torus on three letters, with ordinary permutation by \(P\). In particular \(T^P=\mu_3=Z(J)\): the center of \(J\) maps into the trivial center of \(P\), and the order on each side is three.

For \(w\in W_k\), the action on \(P\) is inner by a uniquely determined \(p_w\in P\). The residual action on \(T\), after applying the inverse of this permutation, commutes with \(P\). The rational two-dimensional representation of \(P\) is absolutely irreducible, so this residual integral automorphism is \(+1\) or \(-1\). It equals \(+1\) for inner ambient actions; for outer actions it equals \(-1\), since the \(E_6\) diagram involution interchanges the mutually inverse order-three fundamental weight classes and hence inverts \(Z(J)\). An inner ambient action fixing the Deligne group lifts to conjugation by an element of \(C\): the lift commutes with the actual connected lifted Deligne image pointwise, as commutators in a finite center are constant. Write \(\epsilon_w\in\{+,-\}\) for this diagram sign. The twisted homomorphism has permutation components \(p'_w=\bar z(w)p_w\) and the same sign. The local tests imply \(p_w,p'_w\) are conjugate in \(P\).

We work after exact inertia alignment. Set \(s=p_t\) and \(K=\mathrm{image}(H\to P)\). It lies in \(Z_P(s)\). Two elementary facts will be used. First,
\[
 H\cap T=T^{\epsilon_t s}.
\]
Second, if \(1-\epsilon_t s\) is invertible on the rational cocharacter space, then \(K=Z_P(s)\): for a representative \(c\) of a commuting component, correct \(c\) by a torus element to solve \(\alpha(t)(c)=c\), using surjectivity of the integral torus endomorphism \(1-\epsilon_t s\). This does not require a section of \(C\to P\).

\paragraph{Matching Frobenius components.} If \(s\) is a transposition, both Frobenius permutations are in its order-two centralizer, so the test at \(F\) already makes them equal. If \(s\) is a 3-cycle, both possible signed 3-cycles have no fixed vectors in the two-dimensional torus Lie algebra; hence \(K=\langle s\rangle\). When Frobenius inverts \(s\), translations by \(K\) conjugate its three possible transpositions. Otherwise apply the tests at \(t^jF\), choosing \(j\) so that \(s^jp_F=1\); the other permutation must equal the identity too. If \(s=1\) and \(\epsilon_t=-\), surjectivity gives \(K=P\). If \(s=1\) and \(\epsilon_t=+\), inertia is inner by a lift \(x\in T\); \(K\) is precisely the stabilizer under permutations of the three coordinates of \(x\). It is trivial, order two, or all \(P\). Frobenius normalizes \(H\), so its component normalizes \(K\), and the two components differ by \(K\). As for the \(D_4\) row in \(E_8\), a conjugate pair in this situation can be aligned in \(K\). Thus in every case one can first modify by \(h\in H\) so that \(d=z(F)\in T^{\epsilon_t s}\).

For \(+1,+s,-s\) with \(s\) a transposition in the last two entries, these fixed tori are connected (respectively \(T\), \((a,a,a^{-2})\), and \((a,a^{-1},1)\), up to permutation). The connected reduction applies. For a negative 3-cycle, the endomorphism \(1+s\) has determinant one, so the fixed group is trivial. There remain two possible types.

\paragraph{A positive 3-cycle.} Now \(T^s=Z(J)=\mu_3\). If \(F\) is outer, its inversion action on \(\mu_3\) gives every \(d\) as a coboundary there. Otherwise choose lifts \(x,y\in C\) inducing the inner actions of \(t,F\), respectively, and \(x\mapsto x^u\) under \(F\) modulo \(Z(J)\). If \(p_F\) is a transposition, local conjugacy of \(y,dy\) forces \(d=1\): a conjugator projects to \(Z_P(p_F)=\langle p_F\rangle\), so multiply it on the right by an appropriate power of \(y\) to put it in \(T\). Then \(d\in(1-p_F)T\) has a coordinate equal to 1, whereas a nontrivial diagonal scalar does not.

If \(p_F\in\langle s\rangle\), take \(j\) with \(a=x^j y\in T\). Since \(x^3\in T^{s}=\mu_3\) and \(u\equiv1\bmod 3\), \([y,x]\) is central. If it is nontrivial its powers exhaust \(\mu_3\); the same is true of \(x^b\alpha(F)(x^b)^{-1}\) for \(b=0,1,2\), and \(x^b\in H\). If it is trivial, \(a\in T^s=\mu_3\), so the cyclic test at \(t^jF\) forces \(d=1\) by centrality. No honest Weil lift to the simply connected cover was assumed: the displayed lifts implement the indicated individual automorphisms, and the test compares their indicated products exactly after multiplication by \(d\).

\paragraph{Pure outer inversion.} Here \(s=1,\epsilon_t=-\), \(H\cap T=V=T[2]\), and the map \(H\to P\) is onto. The permutation action on \(V\) is the faithful standard action on the three nonzero vectors of \(\mathbb F_2^2\). Any extension of \(S_3\) by this module is split: the normal order-three subgroup acts fixed-point freely on \(V\), its positive cohomology with \(V\)-coefficients vanishes by coprimality, and the invariants vanish as well, so \(H^2(S_3,V)=0\) by inflation/spectral sequence. Equivalently, the preimage of the 3-cycle subgroup has four Sylow 3-subgroups, permuted simply transitively by \(V\); the stabilizer in \(H\) of one has order six and intersects \(V\) trivially. Thus \(H\cong V\rtimes S_3\cong S_4\) by its affine action on the four points of \(V\).
Replace \(F\) by \(F\) or \(Ft\) so its ambient action is inner; this is again a Frobenius lift and \(z(Ft)=z(F)\). Let \(y\in C\) implement this inner action. It normalizes \(H\). Since every automorphism of \(S_4\) is inner, pick \(h_0\in H\) inducing the same action. The group \(Z_C(H)\) lies in \(T\), as its image centralizes all of \(S_3\); it equals \(T^{P}=\mu_3\). Thus \(y\in\mu_3 h_0\). The local test implies \(h_0\) and \(dh_0\) are conjugate in \(C\), where \(d\in V\). Any such pair is already conjugate in \(H\): the conjugacy classes of \(S_4\) are distinguished by element order \emph{and} cycle type of the image in \(S_3=S_4/V\). For image \(1\) the orders are 1 or 2, for a transposition they are 2 or 4, and for a 3-cycle there is a single class. These invariants are preserved by \(C\)-conjugation. Take the resulting conjugator in \(H\); it conjugates \(y\) to \(dy\), as needed. This proves the indicated \(E_6\) row, not the entire \(E_6\) table.

\section{Ambient \texorpdfstring{\(D_4\)}{D4} with triality}\label{sec:triality}
Let \(J=\Spin(8)\) and assume the diagram image of \(W_k\) contains a 3-cycle. The lifted homomorphism \(D\to J\) (the domain is simply connected) has a triality-invariant conjugacy class, since the reference action fixes its image pointwise in \(\Aut(J)\) and hence fixes the lifts by connectedness of \(D\). The defining orthogonal representation gives a partition of 8 with each even part of even multiplicity; conversely these are precisely the orthogonal \(\SU(2)\) representations, splitting into two oriented classes for a very-even partition. To test triality invariance form the four dominant Cartan entries \(a\ge b\ge c\ge |d|\) of the triple: take the four largest vector weights, with both allowed signs of \(d\) when nonzero. The three outer labels are \(a-b,c-d,c+d\). They must be equal. Enumeration of the partitions (the elementary routine in \texttt{checks/triality.py}) yields only
\[
 1^8,\quad 7\,1,\quad 5\,3,\quad 3^2 1^2,\quad 3\,2^2 1,\quad 2^2 1^4 .
\]
This is a necessary test; no assertion of actual occurrence of an arbitrary Weil action is needed to cover every case.

Denote \(V=Z(J)\cong C_2^2\); diagram permutations act faithfully on its three nonidentity elements. Since the inertia diagram is cyclic normal in the Weil diagram image, it is either trivial or has order three: a subgroup of \(S_3\) containing a 3-cycle is \(C_3\) or \(S_3\), neither allowing normal \(C_2\).

For the zero triple \(C=J\) and its subgroup fixed by finite-order inertia is connected by Steinberg. For \(7\,1\) and \(5\,3\), the special orthogonal centralizer consists of simultaneous signs on the two distinct odd-dimensional summands; its preimage is exactly \(V\). The full preimage, here and below, commutes with the lift of the connected triple. If inertia acts on \(V\) through order three, \(V^{t}=1\); if its action is trivial the use of the single test at \(F\) is already legitimate in \(H=V\). For \(3\,2^2 1\), the two odd summands again have equal signs and the even pair has a connected quaternionic \(\mathrm{Sp}(1)\) centralizer in dimension four. This simply connected factor lifts faithfully from the vector quotient. The four central elements of \(J\) meet it trivially (the deck involution is not in this lift, and \(-I\) in vector dimension eight changes both odd summands). Counting the two components in the orthogonal quotient and the two sheets gives \(C=\SU(2)\times V\). Both factors are invariant under the Weil action, so the two cocycle equations separate. The first has connected finite-order inertia fixed group, the second was just settled. For \(2^2 1^4\) the special orthogonal centralizer is \(\mathrm{Sp}(1)\times SO(4)\). Its full preimage is the connected simply connected product \(\SU(2)^3\): the spin cover is trivial on the first factor and is \(\Spin(4)\) on the second. The lift of the first factor is injective in the vector quotient and so does not meet the kernel of the second. Steinberg applies, also if factors are permuted.

It remains to treat \(3^2 1^2\). In the vector quotient the centralizer is \(S(O(2)\times O(2))\); the first plane of multiplicities repeats three times and the second once. Its torus has connected preimage \(T\) because the second rotation has odd winding in \(SO(8)\). A simultaneous reflection changes signs on exactly four orthogonal vector directions, so its Clifford lift squares to \(+1\) and inverts \(T\). Consequently \(C=T\rtimes\langle c\rangle\), \(c^2=1\), \(cxc^{-1}=x^{-1}\) for \(x\in T\). All of \(V\) lies in \(T\), since \(\pm I\) lies in the vector torus and that torus has connected preimage; hence \(V=T[2]\). Since \(C/T=C_2\) is abelian with trivial automorphism group, every cyclic-test coboundary has trivial image there. In particular, after alignment, \(d=z(F)\in T^{t}\). The Weil action on the lattice of \(T\) has finite image: inner ambient actions act by \(+I\) or \(-I\) via lifts in \(C\); the diagram image is finite. Modulo two its action on \(V\) is exactly the given ambient diagram action.

If inertia has trivial diagram and is inner by \(x\in T\), use the connected torus \(T\). If it is inner by \(x\notin T\), \(T^t=V\) and Frobenius induces a 3-cycle there, since inertia has trivial diagram. Hence \(1-F\) is onto \(V\). Now suppose inertia has diagram order three. Its lattice matrix \(R\) has reduction of order three and \(R^3=\pm I\), so it has order three or six and no eigenvalue 1 (its dimension is two). For order six \(\det(1-R)=1\), so \(d=1\). For order three \(U=T^R\) has order three. The map \(1-R\) is surjective on \(T\); adjust the splitting involution \(c\) by a torus element so that \(\alpha(t)(c)=c\). Such a lift in the nontrivial component is always an involution. On \(C\), write \(F(x)=M(x)\) for \(x\in T\) and \(F(c)=b c\). Normalization of \(\langle\alpha(t)\rangle\) gives \(b\in U\) and \(MRM^{-1}=R^{\pm1}\). We have \(d\in U\). If \(M\) inverts \(U\), then \(1-M\) maps \(U\) onto itself and there is nothing to prove.

Suppose \(M\) fixes \(U\) pointwise. Choose \(j\) with
\[
 (1-R^jM)T\,\cap\,U=1 .
\]
To verify existence when \(M\) commutes with \(R\), average a positive inner product over the finite image on the lattice. The real orthogonal centralizer of \(R\) consists of rotations; the resulting finite group of rotations is cyclic, contains order three, and a two-dimensional integral rotation has order only \(1,2,3,4,6\) (its characteristic polynomial). Therefore it lies in \(\{\pm R^j\}\), and a negative element inverts \(U\), so positive \(R^j M=1\) is achievable. In the noncommuting case \(M\) is a reflection for the same invariant metric: hence \((R^jM)^2=1\). It fixes \(U\) and acts by inversion on its own \(1-R^jM\) image; the intersection is at most 2-torsion, and \(U\) has odd order.

Finally consider the required test at \(t^jF\). Its action is \(R^jM\) on \(T\), and sends \(c\mapsto bc\) since \(R(b)=b\). The values of \(v\alpha(t^jF)(v)^{-1}\) for \(v\in C\) run through \((1-R^jM)T\) and \(b^{-1}(1-R^jM)T\), using the two components \(T,Tc\). The cocycle value \(d\in U\) must therefore be \(1\) or \(b^{-1}\). The latter is exactly \(c\alpha(F)(c)^{-1}\), with \(c\in H\); both possibilities are global coboundaries. This proves the ambient triality branch, without selecting a globally invariant vector node.

\section{Outer unitary type at cyclic inertia}\label{sec:unitary}
Let \(J=\SU(n)\) and suppose the diagram character of \(W_k\) is nontrivial (\(n\ge3\)). We include the proof since mere comparison of projective characters does not lift a determinant sign. Pull back \(\mathrm U(n)\rtimes\langle\kappa\rangle\to\Aut(J)\) along the given action. This gives an honest unitary/antiunitary representation \(r\) of the pullback, and another \(r'(p)=z(\ell)r(p)\) over the same \(\ell\in L\), agreeing on the scalar kernel. The Deligne image lifts canonically, and each Weil lift commutes with it: its projective commutator is a scalar character on the perfect connected \(\SU(2)\). By normalization the two Deligne lifts agree.

On the subgroup of linear elements the two representations have identical characters by the local tests (for all products with the Deligne subgroup). They are conjugate by a unitary: apply character orthogonality to the common compact closure of the pair in \(\mathrm U(n)^2\). After alignment, choosing one antiunitary \(a\), the two antiunitary operators implement the same automorphism of the linear representation, and their squares are the same linear operator. They are conjugate by the unitary commutant of the latter representation. Indeed decompose into distinct linear isotypic pieces. On a pair of pieces exchanged by \(a\), choose an intertwiner on one, transport it to the other by the two antiunitaries, and consistency is exactly the square identity. On a fixed irreducible isotypic piece \(U\otimes M\), choose a common antiunitary intertwiner on \(U\); the two induced antiunitaries on \(M\) have the same square, which is scalar because \(a^2\) acts on the \(U\) factor. This scalar is \(+1\) or \(-1\); orthonormal real or quaternionic bases conjugate them. This constructs a global unitary conjugator \(S\).

On an outer element its determinant changes by \((\det S)^2\); since \(z\) has determinant one, \(\det S=\pm1\). Only \(-1\) needs consideration. Comparing \(S\) with the determinant-one local implementer at any outer Weil element produces a determinant-\(-1\) unitary commuting with it and \(D\). Its unitary eigenvalues occur in conjugate pairs because an antiunitary commutes with it. Hence its \(-1\)-eigenspace is an \emph{odd}-dimensional complex subspace stable under this element and all of \(D\). A single odd-dimensional subspace globally stable under \(W_k,D\) would correct \(\det S\) by reflecting that subspace. We now produce one.

Use the \(D\)-isotypic pieces \(U_d\otimes M_d\), indexed by the dimension \(d\) of the irreducible. An antiunitary Weil element factors there as the standard commuting real/quaternionic structure \(j_d\) on \(U_d\), \(j_d^2=(-1)^{d-1}\), times an antiunitary on \(M_d\). A linear Weil element acts on \(M_d\). The unitary commutant of the whole semilinear action has zero Lie algebra: every commuting skew-Hermitian endomorphism is already traceless since a commuting antiunitary conjugates its trace. Thus any positively dimensional subgroup of real unitary intertwiners below contradicts the assumed ellipticity.

If inertia is inner, lift its projective generator to a unitary \(T\), and take an antiunitary Frobenius \(F\). The scalar kernel acts trivially on subspaces, hence these two operators and \(D\) suffice for invariant subspaces. On any \(M_d\), Frobenius permutes the eigenspaces of \(T\) (the relation is \(FTF^{-1}=\lambda T^u\)). An even-length cycle would give a commuting circle, acting on successive spaces by alternating phases and trivially elsewhere. Thus each cycle length \(l\) is odd. On a single space in such a cycle the antiunitary multiplicity operator \(F^l\) must have zero-dimensional unitary centralizer: any positive-dimensional group extends by transport around the cycle. A nonzero-dimensional complex space with such an antiunitary has dimension one: split by the unitary square, whose nonreal conjugate pairs contribute unitary factors, the \(-1\) space a compact symplectic factor, and the \(+1\) space a real orthogonal factor. A positive-dimensional multiplicity space with zero-dimensional commutant must have only the real factor of dimension one. The cyclic-test odd subspace at \(F\) guarantees that some odd \(d\) is present; an entire \(T\)-weight cycle in that \(M_d\) gives a global subspace of odd dimension \(ld\).

If inertia is outer, take its antiunitary generator lift \(T\) and a linear Frobenius \(F\), replacing a lift by \(Ft\) if necessary. The local odd subspace at \(t\) gives an odd \(d\) and an odd-dimensional complex multiplicity subspace stable under its antiunitary operator \(B\) on \(M_d\). The square of \(B\) must have a nonzero \(+1\) eigenspace there: nonreal eigenvalues are paired and the \(-1\)-space is quaternionic. Let \(M^+\) be the entire \(+1\) space on \(M_d\). Because \(d\) is odd, it also gives the \(+1\) eigenvalue of \(T^2\) on the full isotypic piece. The relation \(FTF^{-1}=\lambda T^u\) has odd exponent \(u\), and upon squaring gives \(F T^2 F^{-1}=(T^2)^u\). Thus \(F\) preserves the \(+1\) space: the kernel of \(T^2-1\) is contained in that of \((T^2)^u-1\), and the latter has exactly the same dimension by conjugacy. On \(M^+\), \(B\) defines a real structure. Multiply \(F\) by a scalar square root of \(\lambda^{-1}\) so that its multiplicity action commutes with this real structure there; it acts as an orthogonal matrix on the underlying fixed real form. A genuine two-dimensional rotation block would give a commuting circle there, extended complex linearly and by the identity elsewhere, contrary to ellipticity. Hence a real eigenline exists. Tensoring its complexification by \(U_d\) is a globally stable odd-dimensional subspace. This rules out the determinant obstruction also in this case.

\paragraph{An order-sixteen comparison.} In the explicit \(\SU(4)\) example of \cite{HH}, unramified outer Frobenius is antiunitary and interchanges the two inertia weight lines on each of two planes. Its square distinguishes the two planes. The traceless skew-Hermitian matrices fixed by the whole action are precisely \(i\,\mathrm{diag}(a,-a,b,-b)\), \(a,b\in\mathbb R\): use the square first, then the distinct inertia weights, then the exchange plus complex conjugation. Thus the fixed Lie algebra has real dimension \emph{two}; trivial Deligne does not shrink it. Inertia is cyclic (order four on the displayed vectors and order two in \(\Aut(\SU(4))\)), so it is \emph{ellipticity}, not cyclicity, which fails.

\section{Spin factors with a preserved vector node}\label{sec:spin}
We treat \(\Spin(N)\), with no triality moving the chosen vector node (a triality transposition fixes one of the three choices and may be relabelled). For odd \(N\) all actions are inner. In even dimension implement automorphisms in the pertinent subgroup by \(\mathrm{Pin}(N)\); projection to \(O(N)\) is the usual twisted Clifford action on the vectors. Put \(P\) equal to the full preimage of \(\alpha(L)\) in the implementing group (\(\Spin(N)\) in odd dimension). Since a test on the individual element \((w,d)\) gives \(z(w,d)=1\) whenever \(\alpha(w,d)=1\), the cocycle factors through \(\alpha(L)\). There are honest representations \(r(x)=x,\ r'(x)=z(\alpha^{-1}\bar x)x\) of \(P\) into the implementing group, where the latter formula uses any preimage of the action \(\bar x\). Their restrictions to deck elements are identical. Their projected real vector representations are isomorphic by equality of characters and compact orthogonal representation theory, passing to the compact closure of their paired image. In using matrices below, conjugation tests for a Weil element are always simultaneous on the whole lifted Deligne group. The lift of Deligne, which centralizes Weil lifts since any resulting deck commutator is continuous into a finite group, is unique by simple connectedness.

Choose a generator of the inertia automorphisms and a Frobenius lift, represented on the real vector space by \(T,F\). In even dimension write \(S=-I\). There are \(\delta\in\{0,1\}\) and an odd \(u\) prime to the order of the inertia automorphism with
\[
 F T F^{-1}=S^\delta T^u .
\]
Indeed choose a representative of the automorphism exponent odd (if its modulus is even this is automatic; otherwise add the modulus). The exponent may also be chosen coprime to the order of \(T\), which divides twice that modulus. For odd \(N\) there is no \(S\) in the special orthogonal vector deck and \(\delta=0\). The full projected Weil subgroup is generated by these matrices and the possible scalar \(S\); closures do not change invariant subspaces.

\paragraph{Orientation of the global vector intertwiner.}
If \(N\) is odd, multiply an orientation-reversing intertwiner by \(-I\). Suppose \(N\) is even and a global orthogonal intertwiner \(B\) has negative determinant. Choose a Pin lift \(\widehat B\). The two Pin representations \(r'\) and \(\widehat B r\widehat B^{-1}\) have the same vector projection, so differ by a character \(\xi:P\to\{\pm1\}\). On the scalar deck element \(-1\) its value is 1, but on the volume element \(\omega\) lifting \(S\) its value is \(-1\), since an odd Clifford word anticommutes with \(\omega\) in even dimension. Lifting the preceding relation gives \(\widehat F\widehat T\widehat F^{-1}=\pm\omega^\delta\widehat T^u\). Applying \(\xi\) forces \(\delta=0\).

In this case the test at inertia, compared with \(B\), yields an orthogonal operator of determinant \(-1\) commuting with \(T,D\). Its \(-1\)-eigenspace has odd real dimension and is stable under both. Some odd-dimensional real irreducible \(D\)-representation \(U_d\) therefore has a multiplicity vector with \(T\)-eigenvalue \(+1\) or \(-1\); the other types of \(\SU(2)\) have even real dimension. Since \(\delta=0\), the corresponding \(T\)-eigenspace is \(F\)-stable (a coprime power fixes the real eigenvalues). The \(F\)-action on the real multiplicity space has no genuine rotation block: a transverse circle of rotations within that plane, acting identically outside this summand and trivially on \(U_d\), would commute with \(T,F,D\), contrary to joint ellipticity. Thus this multiplicity space has a real \(F\)-eigenline, and its tensor with \(U_d\) is an odd-dimensional globally invariant real subspace. Reflection in it corrects \(\det B\). An even intertwiner therefore exists in all cases.

\paragraph{Residual spin character and a local sign test.}
Apply a Spin lift of the even intertwiner, so that the vector representations are identical. The Pin difference is now a quadratic character \(\chi\) trivial on deck elements and on connected \(D\); it is determined by its values on \(t,F\). For a globally invariant even-dimensional real subspace \(U\), a Clifford volume element of \(U\) is an even available conjugator, with associated character \(\det(w|_U)\): conjugating the even word by a Pin lift gives this multiplicative sign independently of the parity of the lift. Products of these characters are consequently attainable.

A necessary test that will suffice below is this: if \(\chi(w)=-1\), then among the \emph{odd-dimensional} real \(D\)-types the real multiplicity operators of the vector image of \(w\) must display both eigenvalues \(+1\) and \(-1\), possibly on different types. Indeed its individual simultaneous Spin conjugator projects to an orientation-preserving operator centralizing \(w,D\). Decompose this compact real representation into isotypic pieces. Its full orthogonal commutant is a product of real orthogonal, unitary and quaternionic unitary groups. Every component is represented by a product of individual orthogonal reflections, acting as \(-1\) on a sum of real-type irreducible subrepresentations and identity elsewhere. The determinant-one constraint makes the sum even-dimensional. The Clifford sign is constant on each component, since the commutator with a chosen lift takes only \(\pm1\), local changes of lift do not affect the sign, and the commutator is continuous. For a real rotation pair the determinant of \(w\) is positive and the dimension contribution even; the same holds for even-dimensional \(D\)-types. An overall negative determinant of \(w\) on an even-dimensional reflected subspace requires both signs on odd-type real multiplicity lines. This proves the test, without requiring the two eigenspaces to be in the same \(D\)-type.

\paragraph{The relevant global blocks.}
Only odd \(d\) is needed. Such a \(D\)-type has a real form \(U_d\) of dimension \(d\) and a real orthogonal multiplicity space. Joint ellipticity implies this multiplicity space is a multiplicity-free sum of absolutely irreducible real modules for the compact closure of \(\langle T,F,S\rangle\): a repeated real type contributes an \(O(m)\) factor with \(m\ge2\); a complex or quaternionic type contributes a positive-dimensional unitary or symplectic centralizer. On the complexification of one such real summand, the \(T\)-weights form a single \(F\)-orbit of length \(l\), and each weight space has dimension one. To see this, fix a weight, take an \(F^l\)-eigenvector there, and span its \(F\)-translates; this subspace is invariant under every generator. In a cyclic eigenbasis \(F^l=\eta I\) with \(|\eta|=1\). The real structure conjugates each weight to its inverse. The permutation on eigenvalues used by \(F\) commutes with inversion, since the extra scalar \(S^\delta\) is real.

If a nonreal weight occurs, there are no real weights in that orbit; inversion acts by the nontrivial commuting fixed-point-free involution of a regular cycle, namely shift by \(l/2\). Then \(l\) is even and \(\eta=1\): on a unit eigenvector \(v_0\) the real conjugation is \(v_0\mapsto cF^{l/2}v_0\), \(|c|=1\), commutes with \(F\), and squaring gives \(\eta=1\). In particular that entire block tensored with \(U_d\) has even dimension, determinant \(+1\) for \(T\) and \(-1\) for \(F\). It supplies the unramified quadratic character.

When \(\delta=0\), every real weight occurs in a length-one orbit with \(T=\lambda=\pm1,\ F=\nu=\pm1\). The full block has dimension \(d\) odd. When \(\delta=1\), real weights occur in length-two orbits, with \(T=\operatorname{diag}(1,-1)\) and \(F\) interchanging the two weight lines; in real unit vectors its square is \(\eta I\), \(\eta=\pm1\). This full block is even-dimensional and has determinant signs \((-1,-\eta)\) on \(T,F\).

\paragraph{Global elimination.}
For \(\delta=0\), if \(\chi(t)=-1\), the local sign test furnishes two real-weight blocks with different \(\lambda\)'s. Reflect their sum to match the required negative inertia sign. For \(\delta=1\), the same local test guarantees at least one real-weight orbit and its whole even block matches the negative inertia sign. Thus it remains only to treat a possible residual character \(\chi(t)=1,\chi(F)=-1\). These modifications preserve the local property because they are global Spin conjugations.

If any odd \(d\) has a nonreal-weight orbit, that block already supplies the residual character. Otherwise for \(\delta=0\) only the sign pairs \((\lambda,\nu)\) above matter. If two pairs have equal \(\lambda\) and opposite \(\nu\), reflecting their sum supplies the desired character. If not, \(\nu\) is a function of \(\lambda\) on the signs present, so either \(\nu\) or \(\lambda\nu\) is constant throughout (this also covers an empty set). Then \(F\) or \(tF\) fails the local sign test, contradicting the residual character. For \(\delta=1\), two real-weight blocks with opposite \(\eta\)'s supply the residual character by their sum. If all \(\eta=-1\), \(F^2=-I\) on all relevant multiplicities and the test at \(F\) fails. If all \(\eta=1\), \((TF)^2=-I\) there and the test at \(tF\) fails. If there is no odd multiplicity block, the test at \(F\) fails directly. The residual character is therefore globally removable. All vector and spin comparisons made here are on the original factor; no putative honest initial Weil lift was used.

\section{Exhaustion of the other exceptional triples}\label{sec:other}
The zero triple for any type has connected inertia fixed group by Steinberg \cite[\S8]{St}. We therefore take a nonzero triple and compute the isogeny type from the integral lattice.

\paragraph{Recovering the root datum.}
Use LT \S11 characteristic-zero triples. Their \S9 component groups are computed in adjoint type. The simply connected ambient cover maps the full compact triple centralizer \(C\) onto its adjoint counterpart, since a lift of an element centralizing the triple commutes with it up to a continuous map into the finite center, hence commutes exactly. Its connected part maps onto the connected part. Put \(Z=Z(J)\), \(P=C/(C^0 Z)\); the printed finite group is \(P\). One must not automatically identify it with \(C/C^0\).
For each orbit, LT give a standard Levi with \(S=Z(L)^0\) a maximal torus of \(C^0\), and the labels \(\tau_i\) of its associated cocharacter \(h\) on the simple ambient roots. Use the ambient simple coroot basis, so \(Y(J)=\mathbb Z^n\). If \(A_{ij}=\langle\alpha_i,\alpha_j^\vee\rangle\), select the Levi rows \(A_L\). For any rational basis matrix \(Q\) of \(\ker A_L\), the restricted character of an ambient root with simple-root coefficients \(r\) is \(\beta=r^t A Q\) and its \(h\)-weight is \(r^t\tau\). For each restriction \(\beta\), subtract its weight-2 multiplicity from its weight-zero multiplicity in the ambient Lie algebra (including the ambient Cartan). Complete reducibility for \(\mathfrak{sl}_2\) shows the difference counts exactly the trivial summands in this \(S\)-weight space. Thus the nonzero restrictions with multiplicity one are precisely the roots of \(C^0\); multiplicity at zero is \(\dim S\). The checks verify both properties at every row. Take the simple roots via the lexicographic positive cone, deleting sums of two positive roots. If \(G\) is an invariant metric on the ambient coroot space (a symmetrization of \(A\)), \(G_S=Q^tGQ\), their embedded coroots are
\[
 h_\beta=Q\frac{2G_S^{-1}\beta^t}{\beta G_S^{-1}\beta^t}.
\]
Indeed the metric on a compact subalgebra is invariant under its Weyl group and the root reflection fixes \(\ker\beta\). The coroot is normal to that hyperplane and pairs to 2. This also covers different root lengths. In particular all computed columns are integral. The gcd of their maximal minors, or equivalently the product of nonzero Smith factors of their matrix, is the index of their span in its saturation in \(\mathbb Z^n\). This is the order of the kernel of the simply connected cover of \(C_{\rm der}^0\). For \(E_6,E_7\), membership of the central generator represented by a fundamental coweight \(z\) in \(S\) is the lattice test \(A_Lz\in A_L\mathbb Z^n\); the center has prime order so this determines \(Z\cap C^0\). The exact script and all small integer input rows are included; no random or floating-point step enters these decisions.

The nontrivial derived kernel orders are as follows (orbit number in LT's numbering).
\[
\begin{array}{ll}
 G_2,E_6 &\text{none}\\
 F_4&3,11:\ 2\\
 E_7&8,21,29:\ 2\\
 E_8&7,20,27,29,42:\ 2;\qquad 22:\ 3 .
\end{array}
\]
Every such row is semisimple. All except \(E_8.22\) have \(P=1\). Total nonzero rows checked: \(4,15,20,44,69\) respectively in \(G_2,F_4,E_6,E_7,E_8\).

\paragraph{An order-two projection detector.}
This treats all rows with a derived double kernel. Here \(C=C^0 Z\), and they have only inner ambient automorphisms. All tests on \(C\) can be made in \(C^0\), since multiplying a conjugator by \(Z\) has no effect. Choose inner lifts \(x,y\in C^0\) of \(t,F\) modulo \(Z\). The simply connected covering product of \(C^0\) has factors of type \(A_1\) only, except that in \(E_8.7\) there is a \(B_3\) factor alongside an \(A_1\). Write the central kernel as \(\{1,z\}\). If it acts only on \(B_3\) the group is \(SO(7)\times\SU(2)\), strongly acceptable: equal characters in the defining real or quaternionic representations conjugate compact images, and an odd orthogonal orientation is adjusted by the central \(-I\) in vector dimension seven. The inner-action pullback argument of \cite[\S6, \texttt{local:inner}]{X} applies.

Otherwise pick a factor \(\SU(2)\) on which \(z\) acts by \(-I\). There is a quotient \(q:C^0\to SO(3)\) from that factor. This quotient kills all central deck ambiguity in assigning the image of a Weil lift (any central element maps to the center of \(SO(3)\)). The two homomorphisms of \(W_k\) to \(SO(3)\) are element-conjugate by the cyclic tests and hence globally conjugate; use the defining real representation and adjust determinant by \(-I_3\). Since their \(t\)-images agree, the conjugator belongs to \(Z_{SO(3)}(q(x))\). Let \(H_0=Z_{C^0}(x)\) for this paragraph. Commuting a lift with a lift of \(x\) defines a homomorphism \(H_0\to\{1,z\}\) whose kernel is connected, being the image of a centralizer in a simply connected compact semisimple group. If its image is trivial, use the connected reduction. If it is nontrivial, the chosen \(\SU(2)\) coordinate of a lift of \(x\) is conjugate to its negative, hence has trace zero: \(q(x)\) is a half-turn. In this case \(q(H_0)\) is the \emph{entire} centralizer of this half-turn. Its connected circle lifts by the circle centralizing the chosen \(\SU(2)\) matrix, all other coordinates held at the identity; a witness for the nontrivial sign gives the other component. Use this surjectivity to adjust the global \(SO(3)\) conjugator's lift in \(H_0\), preserving inertia exactly. The remaining Frobenius difference then projects trivially to \(SO(3)\), and a lift has central \(\SU(2)\) coordinate, so its sign in \(\{1,z\}\) must be trivial. It lies in the connected kernel and the reduction applies.

\paragraph{Small component groups with simply connected derived part.}
For \(F_4,E_7,E_8\) there are no outer ambient actions. In all rows with \(|P|\le2\), \(C/C^0\) is abelian (a central extension of a cyclic group by the ambient center modulo its intersection with \(C^0\)). Therefore all local coboundaries have values in \(C^0\). If an inertia lift \(x\in C\) maps trivially to \(P\), it is central times an element of \(C^0\); its centralizer in \(C^0\) is connected because \(C^0_{\rm der}\) is simply connected. Explicitly write \(C^0=Z(C^0)^0 C^0_{\rm der}\); after lifting the inner element to \(C^0_{\rm der}\), a commutator in that subgroup is tested injectively there. Thus its fixed subgroup is the product of a torus and a connected semisimple-element centralizer. If \(x\) maps nontrivially to \(P=C_2\), replace \(F\) by \(F\) or \(Ft\) so that an implementing element \(y\) lies in \(C^0Z\), and choose it in \(C^0\). The local test at that lift reads \(z(F)=g y g^{-1}y^{-1}\) with \(g\in C\). By changing the cocycle by an inertia-preserving conjugation by \(x^j\), and modifying \(g\) by a central element, make its new conjugator belong to \(C^0\). The new difference is in \(C^0_{\rm der}\), and is fixed by \(t\). The fixed subgroup of the finite-order automorphism on the simply connected semisimple \(C^0_{\rm der}\) is connected, so the difference is removable.

For \(E_6\) arbitrary diagram is allowed. Its rows besides number 11 have \(P=1\) except numbers 4 and 17 with \(P=C_2\). In the former class \(C=C^0Z\); if \(Z\not\subset C^0\) the center has prime order three, so this is the direct product \(C^0\times Z\), both factors characteristic under the reference action (the latter as ambient center). The \(Z\)-cocycle vanishes on the kernel of its cyclic sign action by individual tests and is a coboundary by testing a generator of its cyclic quotient. It thus suffices to handle \(C^0\). If the inertia acts by an inner ambient automorphism, this is inner on \(C^0\) and its fixed group is connected as above. For outer inertia choose \(F\) or \(Ft\) inner in the ambient group. Its action on \(C^0\) is inner, so the test gives a commutator in \(C_{\rm der}^0\). Use connectedness of its inertia fixed group. For orbit 4, \(C^0\) is semisimple simply connected and \(C/C^0=C_2\) by the center membership check. The quotient action is trivial; hence \(z(F)\in C^0\) and its inertia fixed group is connected. For orbit 17 the centralizer is a central extension of \(C_2\) by \(C_3\), hence cyclic of order six. On its order-two factor all tests force triviality, and on its order-three factor the preceding cyclic-sign argument applies.

\paragraph{Other noncyclic component groups.}
When \(P=S_3\) and \(C^0\) is nontrivial the rows (apart from the exceptional \(E_6.11\) already treated) are \(E_7.15\), \(E_8.13,17,39\). The center of \(E_7\) lies in \(C^0\) at row 15. All these connected parts are simply connected. Apply the \(S_3\)-component argument of \(E_8.13\) verbatim to inner Weil lifts: the action of \(t\) on the implementing group is defined by an actual lift \(x\), and components of that lift and of Frobenius are unambiguous since the ambient center is in \(C^0\). Central scalars in the power relation do not affect its component or the fact that Frobenius normalizes the fixed group. For \(E_7.15\) and \(E_8.17\), the connected part is \(\SU(2)^3\); the two representatives act as distinct transpositions on the three factors (see \texttt{checks/exceptional\_specials.py}, LT pp.~99,131). Stabilizers of a triple of conjugacy classes are again \(1,C_2,S_3\), not \(C_3\). In \(E_8.39\) the connected part is \(\SU(2)\); all automorphisms are inner and its class stabilizer is all of \(S_3\).

It remains to describe the finite-centralizer rows with noncyclic components. In centerless ambient groups the possibilities are \(S_3,S_4,S_5\) (and the trivial or order-two cases were already treated). Here the two maps are honest homomorphisms, with identical normal cyclic inertia generator \(x\). The following finite certificate checks all cases, with no possible field-dependent size cutoff. For \(S_n\), \(n\le5\), take each permutation cycle type representative \(x\), list its centralizer and the normalizer of \(\langle x\rangle\), and take one Frobenius \(y\) per centralizer-conjugacy class in that normalizer. For pairs \(y,y'\) acting identically on \(x\), discriminate by the cycle types of \(x^j y^l\) for \(0\le j<|x|\) and \(0\le l<\operatorname{lcm}(|y|,|y'|)\). The integer permutation code \texttt{checks/verify\_fusion.py} finds that all distinct classes differ on at least one tested word: for \(n=2,3,4,5\) the counts of distinct same-action pairs checked are \(2,7,36,95\). This suffices because every such word is an individual Weil test.

The only finite noncyclic exceptional row with an extra ambient central component of order two is \(E_7.33\): a central extension of \(S_3\) by \(C_2\). It is one of two groups \(C_3\rtimes C_4\) or \(S_3\times C_2\). Indeed the preimage of the 3-cycle group is cyclic of order six, its unique order-three subgroup is normal, a lift of a transposition inverts it and has square \(1\) or the central involution. For either group check all lifted pairs \(x,y\) and alternative \(y'\) conjugate to \(y\). With \(x\) fixed, construct the subgroup of the direct square generated by \((x,x),(y,y')\), of order at most 144, and test whether each pair of coordinates is conjugate. If so the routine verifies the existence of \(h\in Z_C(x)\) with \(hyh^{-1}=y'\) (272 accepted triples in each group). A discrepant word in the subgroup is a valid obstruction by testing a corresponding Weil word in its two implementing lifts: the kernel ambiguity is a \emph{common} central element. The remaining finite rows with extra ambient center are abelian, admitting only trivial inner coboundaries. This exhausts the 152 nonzero exceptional rows. The statement for \(G_2\) also follows directly from strong acceptability.

\paragraph{The full integral root datum, including central gluing.}
For every row the second program \texttt{checks/full\_root\_data.py} uses a Smith decomposition \(U A_L V=D\) with unimodular \(U,V\). The trailing columns \(Y\) of \(V\) give an integral basis of the full maximal torus cocharacter group, not just a rational basis. It reports simple coroots in \(Y\)-coordinates and the corresponding root rows \(2h_\beta^t GY/(h_\beta^t G h_\beta)\) in the dual basis. These give the full root datum and determine the actual compact connected group, even when a central torus meets the derived group nontrivially. More explicitly, adjoin columns spanning the integral kernel of the root-row matrix to the simple-coroot columns, in that order, obtaining an invertible integral matrix \(M\) in \(Y\)-coordinates. The central product from the identity central torus times the simply connected derived cover has kernel \(M^{-1}\mathbb Z^{\mathrm{rank}\,T}/\mathbb Z^{\mathrm{rank}\,T}\); its actual gluing generators and the center's invariant factors are tabulated in the supplementary JSON. Independently enumerating the subgroup with zero central-torus coordinates reproduces all previously computed derived kernel orders.

\paragraph{Actual simply connected component groups in the residual central-extension rows.}
The positive comparison above checked both abstract double extensions, but the ambiguity in LT's adjoint component convention can in fact be removed in every row. If \(Z(J)\not\subset C^0\) and the adjoint table component group is nontrivial, the only cases in the input are \(E_6.17\) and \(E_7.18,33,37,41\). For \(E_6.17\) the answer is \(C_6\). At \(E_7.37,41\), pp.~116,119, the component representative is \(h_4(-1)\) and squares to one, so both groups are \(C_2^2\). At \(E_7.33\), p.~113, use LT's actual lifts
\[
 c_1=h_2(\omega)h_3(\omega)h_5(\omega),\qquad
 c_2=n_2n_3n_5h_3(-1)h_4(-1).
\]
The three roots \(2,3,5\) are pairwise orthogonal in Bourbaki numbering, so their rank-one subgroups commute. For \(w=s_2s_3s_5\) and \(y=\alpha_3^\vee+\alpha_4^\vee\), the square of \(c_2\) has cocharacter \(\sum_{i=2,3,5}\alpha_i^\vee+y+w^{-1}y=0\bmod 2\), using \(n_i^2=h_i(-1)\). Also \(c_1^3=c_2^2=1\) and \(c_2c_1c_2^{-1}=c_1^{-1}\) by the same reflections. The resulting \(S_3\) maps isomorphically to the adjoint component group; the actual centralizer is \(S_3\times C_2\).
At \(E_7.18\) on p.~101, \(c=n_b n_a h_2(-1)\) with orthogonal \(b=(111000;1),a=(111100;0)\) in the table's horizontal/vertical coordinates. With \(w=s_b s_a\), the cocharacter \(b^\vee+a^\vee+\alpha_2^\vee+w^{-1}\alpha_2^\vee\) vanishes modulo two, so this lift also squares to one. It follows that \(\pi_0(C)=C_2^2\) at this row. All sign calculations use actual Chevalley representatives, not merely their Weyl actions, and are repeated by \texttt{checks/actual\_components.py}. Together with the integral root data this determines the actual component group in every exceptional row. We do not need to claim a splitting over the connected centralizer in every other row.

\section{A local parameter in type \texorpdfstring{\(E_8\)}{E8}}\label{sec:example}
In the \(E_8\) orbit 22 choose its indicated compact triple and its centralizing \(\PU(3)\). Over \(k=\mathbb Q_7\) the Weil group surjects onto \(C_3\times C_3\) by mapping tame inertia and Frobenius onto the two generators: the tame relation holds because \(7\equiv1\bmod3\). Send these generators to the projective classes \(t=\operatorname{diag}(1,\omega,\omega^2)\) and \(f\) the cyclic shift on three basis vectors. They commute projectively and generate \(C_3^2\) (the permutation part and then the diagonal part force trivial exponents for a scalar). The reference action of \(W_k\times D\) is inner by this product. Its inertia is cyclic and the fixed Lie algebra is zero: inside the triple centralizer's Lie algebra, fixing \(t\) restricts to the traceless diagonal matrices, and the cyclic shift fixes only scalars. This realizes the disconnected projective-centralizer case of orbit~22.

This example does not meet the coprimality alternative of Nie's finite Artin test \cite[Theorem~9.1]{NieSplit}. For the semisimple Weil part normalized with the Deligne cocharacter, the cube of Frobenius lies in that cocharacter torus. The identity component of the Weil-part Zariski closure is contained in the torus: inertia and the compact shift are finite and multiplication by the cocharacter commutes with both. But \(t\) of order three is not in that torus: as it centralizes the whole triple, membership in its image would make it central in the connected triple, whose center has order at most two. Thus the component group contains order three, dividing the \(E_8\) Weyl-group order. The other alternative of that theorem, acceptability of the entire connected dual, does not hold for \(E_8\). Furthermore in the cyclic-kernel theorem \cite[Theorem~11.1]{NieSplit} the component group of the compact Weil action on \(J\) itself is \(Q=C_3^2\), with \(T=1\); again its order is not Weyl-coprime. The comparison here concerns this local example. Its realization on a pair of marked curves is a separate question.

\section{The metacyclic reduction}\label{sec:meta}
Let \(\Gamma=\alpha(W_k)\). Suppose there is a finite cyclic \(A\triangleleft \Gamma\) with cyclic quotient (finite or infinite). The cocycle already normalized to vanish on \(D\) vanishes on every \(w\in\ker(\alpha|_{W_k})\) directly by the cyclic test. It thus descends to a cocycle of \(\Gamma\) with values in the triple centralizer. For any word in \(\Gamma\), lift the word to \(W_k\); all local tests used above hold on it and on \(D\) simultaneously. Choose any lift \(t\) of a generator of \(A\) and any lift \(F\) of a generator of \(\Gamma/A\); the trivial subgroup or quotient is permitted. Normalize \(z(t)=1\). Then \(z\) vanishes on the preimage of \(A\), and \(z(F)\in C^{\alpha(t)}\). If \(\Gamma/A\) is finite one may pull back the presentation on \(t,F\) to one with an infinite cyclic quotient (or just retain the finite relation); proving that one \(h\in C^{\alpha(t)}\) removes \(z(F)\) requires no relation on the order of \(F\). Indeed \(C^{\alpha(t)}\cap C^{\alpha(F)}=J^{\alpha(L)}\), and \(F\) normalizes the subgroup generated by the action of \(t\). Every case above uses precisely this normality, finite order of \(\alpha(t)\), the cyclicity of the quotient, joint Lie fixed space zero, and simultaneous tests on words in \(t,F\) and \(D\). Thus the two-generator argument applies without identifying \(A\) with inertia. The good classical types treated by strong acceptability already need no inertia assumption. In the initial cyclic-inertia situation \(\Gamma/\alpha(I_k)\) is a quotient of \(\mathbb Z\), which recovers the first case. This completes the proof of Theorem~\ref{thm:comparison}. In fact joint ellipticity forces \(\Gamma\) finite in the finite-cyclic-by-cyclic case: a positive power of \(F\) centralizes \(A\), hence is central in \(\Gamma\); the identity component of its compact cyclic closure would be a torus in \(\Aut(J)^0\) centralizing \(\alpha(L)\). Its Lie algebra lies in \(\operatorname{Lie}(\mathrm{Inn}(J))^{\alpha(L)}=0\). A zero-dimensional compact Lie subgroup is finite, hence \(F\) has finite order and so does \(\Gamma\).

This extends the local result to genuinely noncyclic inertia on the \emph{original} field. Set \(k=\mathbb F_3((u))\); the two Artin--Schreier equations \(X^3-X=u^{-1}\), \(Y^3-Y=u^{-2}\) give a totally ramified Galois group \(C_3^2\). Indeed every nonzero \(\mathbb F_3\)-combination of the right-hand sides has pole order 1 or 2. An element of \(k\) of negative valuation has its image under \(x\mapsto x^3-x\) of pole order divisible by three, whereas an integral element has integral image. The two classes are independent, giving degree nine by Artin--Schreier theory; every one of the four degree-three quotients is ramified, as a root of the corresponding reduced equation must have nonintegral valuation in the base normalization. A nontrivial unramified quotient would yield an unramified cubic subextension. Map this (entirely inertia) group to the projective clock/shift subgroup of the preceding \(E_8\) example, centralizing the same compact triple \(D\). The Weil image and the inertia image are both \(C_3^2\), which is not cyclic but has a cyclic normal subgroup and cyclic quotient; the fixed Lie algebra is still zero. This gives a bounded local example on an unacceptable group.

\paragraph{The boundary for general finite Weil actions.}
Chenevier and Gan \cite[Proposition~8.5]{CG} construct discrete type-IIIa unacceptable finite-image Weil maps over \(p\)-adic fields. Let \(r,r':W_k\to\Spin(7)\) be such an element-conjugate, nonconjugate pair and use trivial Deligne. Set \(\alpha=\operatorname{Int}r\), \(z(w)=r'(w)r(w)^{-1}\). Discreteness is exactly the vanishing of the joint fixed Lie algebra. Elementwise conjugacy makes \(z\) locally a coboundary on each cyclic subgroup, yet a global coboundary would conjugate \(r,r'\). Their result thus rules out extending ours to \emph{all} finite Weil actions with discrete fixed Lie algebra. The metacyclic hypothesis here concerns the \emph{actual action image}; it is not implied by the tautology that local Weil groups are extensions of inertia by a cyclic group. For a trivial Deligne map the present metacyclic case already follows directly from the connected inertia fixed group of \(J\), which provides a particularly short cross-check of this boundary.

\section{Artin tests through the diagram group}\label{sec:artin}
\begin{proposition}[A sufficient centralizer condition]\label{prop:artin}
Let \(\Omega\) be a finite pinned diagram group and \(E=J\rtimes\Omega\). Let \(\phi_i:W_k\times D\to E\) be \emph{bounded} compact parameters with the same projection to \(\Omega\) (trivial on \(D\)). For every finite-dimensional irreducible representation \(r\) of \(J_{\mathbb C}\rtimes\Omega\) and every irreducible unitary Weil representation \(\tau\) on the \emph{original} \(W_k\), assume equality of the Artin gamma factors for \(r\circ\phi_i\) twisted by \(\tau\) with one fixed nontrivial additive character. Suppose for \(\alpha=\operatorname{Ad}(\phi_1)|_J\) that its Weil image contains a finite cyclic normal subgroup with cyclic quotient as in Theorem~\ref{thm:comparison} and that \(\operatorname{Lie}(J)^{\alpha(W_k\times D)}=0\). Assume also that the centralizer \(Z_E(\phi_1(W_k\times D))\) maps onto \(\Omega\). Then \(\phi_1,\phi_2\) are conjugate by \emph{one element of \(J\)}. A sufficient condition for the centralizer hypothesis is that \(\phi_1(W_k)\) be abelian and project onto \(\Omega\). When \(\Omega=1\) the centralizer condition is automatic.
\end{proposition}

\begin{proof}
A bounded linear parameter is a sum \(\bigoplus_{\sigma,d} m_{\sigma,d}\sigma\otimes S_d\), with \(\sigma\) an irreducible unitary Weil representation and \(S_d\) the dimension-\(d\) irreducible of \(D\). The Artin \(L\)-factor is a product of \(L(s+(d-1)/2,\sigma)\). For a given \((\sigma,d)\), the order of vanishing of \(\gamma(s,V\otimes\sigma^\vee,\psi)\) at the \emph{real} point \(s=-(d-1)/2\) equals \(m_{\sigma,d}\). Indeed the numerator \(L(1-s,(V\otimes\sigma^\vee)^\vee)\) of the gamma ratio is regular and nonzero there, by boundedness, and the epsilon factor is a nonvanishing monomial. A denominator pole can arise only at the same \(d\): all eigenvalues of the unitary Weil part have absolute value one. Its order there is the multiplicity of eigenvalue \(1\) of Frobenius on \((\sigma'\otimes\sigma^\vee)^I\), hence \(\dim\operatorname{Hom}_{W_k}(\sigma,\sigma')\), since Frobenius is diagonalizable. This recovers the full linear Weil--Deligne representation for each \(r\), not just its underlying Weil restriction. Compare the finite generic test of \cite[\S9]{NieSplit}. Equivalently one can impose linear-isomorphism tests directly.

Thus the characters of all irreducible representations agree on the two images of every \((w,d)\). Finite-dimensional representations of compact \(E\) extend to the indicated complexification (complexify the connected representation, retaining the finite diagram operators). Their characters separate compact conjugacy classes by Peter--Weyl or central averaging. This first yields conjugacy in \(E\), \emph{not} in \(J\). The following synchronization is useful. Fix \(w\) and let \(K\) be the closure of the powers of \((\phi_1(w),\phi_2(w))\) in \(E^2\), with generator \(a\). In a maximal circle \(S\subset D\) choose \(s_0\) such that \((a,s_0)\) generates a dense subgroup of \(K\times S\). To see this, every nontrivial continuous character \((\chi,m)\) must be nontrivial at \((a,s_0)\). For \(m\ne0\) this excludes only countably many choices in all; for \(m=0\) it follows from density in \(K\). The character group of this compact abelian Lie group is countable. A conjugator between the two values at \((w,s_0)\) therefore aligns, by taking limits of powers, the two \(w\)'s and the restrictions of both parameters to the entire circle \(S\).

After that conjugation the two maps of \(D\) land in \(H=Z_J(\phi_2(w))^0\), by connectedness. Maps of \(\SU(2)\) to a connected compact group agreeing on the standard circle are conjugate there; the conjugator in this application leaves \(\phi_2(w)\) fixed. For completeness, their triples in the complexified algebra have the same neutral \(h\). For a raising element \(e\), the raising map \(\operatorname{ad}(e):\mathfrak h_0\to\mathfrak h_2\) is surjective, by the \(\mathfrak{sl}_2\) weight strings. Thus the two algebraic orbits under the connected centralizer of \(h\) are open in the irreducible vector space \(\mathfrak h_2\), and coincide. The lowering element is then unique, as raising is injective on weight \(-2\). Polar decomposition of the complex conjugator gives one in \(H\): its positive part commutes with the first compact triple. For this completion of the triple see \cite[\S5, \texttt{local:triple}]{X} and \cite[proof of Theorem~11.1]{NieSplit}. We use it for each single \(w\) in a \emph{disconnected} target. We have obtained one \(E\)-conjugator for \(w\) and all of \(D\). Multiply it on the \emph{right} by an element of \(Z_E(\phi_1(W_k\times D))\) with inverse component; it remains a conjugator and now lies in \(J\). Apply the fixed-factor theorem to \(z(x)=\phi_2(x)\phi_1(x)^{-1}\in J\) to conclude. This is where we combine the conjugators for different Weil elements.
\end{proof}

\paragraph{Nonsplit, noncyclic wild inertia in type \(E_6\).}
Let \(k=\mathbb Q_2\), \(J\) compact simply connected of type \(E_6\), and \(\theta\) the pinned diagram involution. Its connected fixed group is \(F_4\) (fold the diagram; \(F_4\) has no central-isogeny ambiguity). Choose in \(F_4\) the compact Deligne triple of orbit \(F_4(a_3)\), LT's \(F_4\) orbit 10, p.~77, whose centralizer in \(F_4\) is finite \(S_4\). In particular pick an involution \(s\) in this centralizer. Use \(W_k\twoheadrightarrow\mathrm{Gal}(k(\zeta_8)/k)\cong C_2^2\), sending its two independent generators to \(s,\theta\in E\). This quotient is entirely inertia: \((X+1)^4+1\) is Eisenstein at two, and the four odd units modulo eight all have square one. The two chosen images commute and are independent (one lies in \(J\), one in the outer component); their adjoint actions are likewise independent, since \(Z(J)\) has order three. They commute with the chosen triple. Their common fixed Lie algebra with that triple lies in the Lie algebra of \(F_4\) by the \(\theta\) test and is zero by the finite triple centralizer there. The true inertia is noncyclic \(C_2^2\) while the Weil image is metacyclic; \(\theta\) itself is in the centralizer and projects to the diagram generator. All hypotheses of the corollary hold for this explicit nonsplit parameter. It is distinguished among bounded competitors over \(\mathbb Q_2\) with the same diagram projection by the original-field linear Artin tests just specified. Neither the two authors' split acceptability problem nor the prepared-tower comparisons supply this statement as written. No global tower occurrence, unbounded generic extension, or unconditional nonsplit converse without the component-correction hypothesis is claimed.

\section{Abelian diagrams and full triality}\label{sec:diagram}
Write \(\pi:E\to\Omega\) and \(\delta=\pi\phi_1=\pi\phi_2\). Keep the boundedness, original-field Artin tests, and elliptic metacyclic Weil-action hypotheses from the preceding section, but do not assume that the full centralizer surjects onto \(\Omega\). Say that these tests \emph{identify} \(\phi_1\) if every bounded \(\phi_2\) with the stated diagram projection and tests is \(J\)-conjugate to \(\phi_1\).
\begin{enumerate}
\item For every \(\Omega\), identification requires
\[
 \pi Z_E(\phi_1(W_k\times D))= Z_\Omega(\delta(W_k)).
\]
Indeed the left side is contained in the right. Lift any \(u\) in the right side to \(h\in E\). The conjugate \(h\phi_1h^{-1}\) has the required projection, parameters and tests. It is \(J\)-conjugate to \(\phi_1\) if and only if \(u\) lifts to the indicated full centralizer (write \(h=j c\)). In particular the \(E\)-orbit alone gives at least the index of the displayed inclusion in \(J\)-classes with identical data.
\item If \(\Omega\) is abelian, \(\phi_1\) is identified \textbf{if and only if} its full centralizer maps onto \(\Omega\). Necessity follows from (1), sufficiency from the previous section. This is an exact criterion for a singleton fibre, not a classification of every non-singleton fibre.
\item For arbitrary \(\Omega\) the following generally different, local condition is sufficient:
\[
 \pi Z_E(\phi_1(w),\phi_1(D))=Z_\Omega(\delta(w))\quad \text{for every }w\in W_k.
\]
In fact the conjugator obtained in the preceding section for \(w\) and all of \(D\) projects to \(Z_\Omega(\delta(w))\). Right multiplication by an inverse-component element of this \emph{local} centralizer gives a \(J\)-conjugator for the whole tested subgroup. Apply Theorem~\ref{thm:comparison}. This only requires the indicated local centralizers. In particular this holds whenever \(\phi_1(D)\subset J^\Omega\) and \(\phi_1(w)=j_w\delta(w)\) with \(j_w\in J^\Omega\) for every \(w\): the pinned copy of every \(u\in Z_\Omega(\delta(w))\) centralizes both factors. When \(\Omega=S_3\), local surjectivity at any \(w\) with \(\delta(w)\ne 1\) is automatic, since \(Z_{S_3}(\delta(w))=\langle\delta(w)\rangle\) and \(\phi_1(w)\) itself centralizes \(\phi_1(D)\).
\end{enumerate}
\paragraph{Negative boundary with actual odd unitary parameters.}
Take \(k=\mathbb Q_{13}\), \(J=\SU(3d)\) for any \emph{odd} \(d\ge1\), and the unramified diagram involution \(\theta\) of complex conjugation; using this outer involution instead of a pinning-equivalent representative does not change the extension (in odd dimension \(3d\) one can choose the real representative). The dihedral quotient \(\langle t,F\mid t^7=F^2=1,\ FtF^{-1}=t^{-1}\rangle\) is a genuine tame Weil quotient: \(13\equiv-1\bmod 7\), so unramified quadratic extension contains \(\mu_7\), and adjoining a seventh root of 13 gives degree 7 totally ramified over it; extend Frobenius by fixing the chosen seventh root. For \(\zeta=e^{2\pi i/7}\) send \(t\) to \(r=\operatorname{diag}(\zeta I_d,\zeta^2I_d,\zeta^4I_d)\), \(F\) to \(\theta\), and send \(D\) diagonally into the three blocks via its real orthogonal irreducible of dimension \(d\). This determinant-one representation is nontrivial for \(d\ge3\). Its centralizer in the Lie algebra after the \(r,D\) tests consists of three scalar skew-Hermitian blocks with trace zero, by Schur's lemma. Complex conjugation negates them; the full fixed Lie algebra is zero. Consider \(\phi_2=\theta\phi_1\theta^{-1}\): it is \(E\)-conjugate and hence gives the very same linear Artin tests, including the full Deligne group. But \(r\) and \(r^{-1}\) have disjoint spectra since \(\{1,2,4\}\) and \(\{6,5,3\}\) are disjoint modulo 7. Thus there is no \(J\)-conjugator even for this single inertia generator; accordingly the \(J\)-synchronous hypothesis of Theorem~\ref{thm:comparison} fails. This elementary example witnesses necessity for genuinely nonzero monodromy as well as for \(d=1\). It is not the even-dimensional same-linear-tests/different-orientation obstruction from the other manuscript, nor is it a claim that outer conjugacy was previously unknown.
\paragraph{An affirmative nonabelian-diagram example unavailable to global component correction.}
Take \(J=\Spin(8)\) with its full pinned triality \(\Omega=S_3\), and \(k=\mathbb Q_2\). The splitting field \(k(\!\sqrt[3]{2},\zeta_3)\) has Galois group \(S_3\): the cubic is Eisenstein, \(k(\zeta_3)/k\) is unramified quadratic, and Frobenius conjugates the tame order-three inertia by inversion. Let \(\delta\) be this quotient. The pinned three-cycle fixes a connected compact \(G_2\); the other diagram permutations fix this folded group pointwise, since they fix the central simple root vector and the sum of the three outer root vectors, and likewise the corresponding negatives. Use inside \(G_2\) its subregular Deligne triple (LT, \(G_2\) orbit 3, p.~73; its centralizer in \(G_2\) is the finite group \(S_3\)), and take an involution \(s\) therein. The independent quadratic character \(\epsilon\) of \(k(\sqrt2)/k\) is ramified, whereas the unique quadratic subfield of the displayed \(S_3\) extension is unramified; hence the joint quotient is \(S_3\times C_2\). Set \(\phi_1(w)=s^{\epsilon(w)}\delta(w)\), writing \(\epsilon\) additively modulo 2. This commutes with \(D\). Joint fixed Lie elements are fixed by all pure pinned \(S_3\) elements of the joint image and lie in the Lie algebra of that \(G_2\); centralizing the triple then forces zero. The Weil action is a quotient of \(S_3\times C_2\), with a finite cyclic normal \(C_3\times C_2\) and cyclic quotient: the images retain this property. Local lifting (3) holds since the inner contributions and the triple are fixed by triality. Yet the global centralizer projects trivially, since \(Z(S_3)=1\). The tests therefore identify this bounded, nonsplit trialitarian parameter on its original field, even though global component correction is impossible. These conclusions are about actual local parameters and do not assert global occurrence on either old tower.

\section{Tests using the Weil group of the original field}\label{sec:weil}
The preceding exact singleton criterion is for tests of the \emph{finite diagram form} \(\widehat J\rtimes\Omega\), where \(\widehat J=J_{\mathbb C}\). Matringe \cite[\S2, p.~4 and Conjecture~6.1]{Mat} uses the Weil form \(^{L}G=\widehat J\rtimes W_k\). Its representations retain the Weil coordinate even when the diagram projection loses information. This distinction explains the example over \(\mathbb Q_{13}\) in Section~\ref{sec:diagram}. We use one fixed nontrivial additive character of \(k\) for all gamma factors.

\begin{theorem}[Weil-form comparison]\label{thm:weil}
Let \(\phi_i:W_k\times D\to E=J\rtimes\Omega\) be continuous compact parameters with the same projection \(\delta:W_k\to\Omega\), where \(\Omega\) is a finite pinned diagram group. Put \(\widehat J=J_{\mathbb C}\). Assume that the first has finite reference Weil image \(Q=\phi_1(W_k)\subset E\). Write \(s:W_k\twoheadrightarrow Q\) for its actual Weil map, \(p:Q\to\Omega\) for the diagram projection, and
\[
 {\cal E}=J\rtimes_{p} Q,\qquad \widehat{\cal E}=\widehat J\rtimes_{p}Q.
\]
Only the diagram \(p\) acts in these semidirect products; \(Q\) nonetheless remembers the actual reference \emph{inner} entries. Write \(\phi_i(w,d)=(u_i(w,d),\delta(w))\) and consider the two original Weil-form sections \(\Phi_i(w,d)=(u_i(w,d),w)\). Suppose that the Artin \(\gamma\)-factors of \(r\circ\Phi_i\) agree for every irreducible algebraic test of \(\widehat{\cal E}\) pulled back through \(\mathrm{id}\rtimes s:\widehat J\rtimes W_k\to\widehat{\cal E}\), twisted by all original-field irreducible unitary Weil representations. In particular, it suffices to assume all Weil-form tests. We obtain for every \(w\) a \emph{single \(J\)-conjugator} for \(w\) and the entire Deligne subgroup, with \emph{no} component-lifting hypothesis. If the reference action \(\alpha=\operatorname{Ad}(\phi_1)|_J\) is elliptic and its Weil image is metacyclic as in Theorem~\ref{thm:comparison}, the two original sections are conjugate by one element of \(J\).
\end{theorem}

\begin{proof}
For the final assertion, finiteness of \(Q\) follows already from the hypotheses on the action. Indeed, Section~\ref{sec:meta} gives finiteness of its Weil image in \(\Aut(J)\), and the map \(E\to\Aut(J)\) has finite kernel. We prove the synchronization assertion assuming only the stated finiteness of \(Q\) and the tests.

\emph{Synchronization.}
Both \(\widetilde\phi_i(w,d)=(u_i(w,d),s(w))\) are homomorphisms to the compact group \({\cal E}\); we have not changed the ground field or restricted Weil elements. The postulated pullback tests are exactly the tests of \(\widetilde\phi_i\) in that group. Surjectivity of \(\mathrm{id}\rtimes s\) preserves irreducibility, and the pulled representations are continuous, semisimple, and algebraic on the connected dual. The linear Artin multiplicity argument and the circle/triple argument above apply verbatim to \({\cal E}\): the finite component group need not inject into the group of diagrams for either argument. We obtain a conjugator \((j,q')\in{\cal E}\) for \(w\) and all of \(D\). The second coordinates give
\[
 q's(w)q'^{-1}=s(w)\qquad\hbox{in the actual group } Q\subset E.
\]
Project \((j,q')\) to \((j,p(q'))\in E\). The original element \(q'\) of \(Q\subset E\) has diagram component \(p(q')\); it centralizes both \(\phi_1(w)=s(w)\) by the displayed equality and \(\phi_1(D)\) since every reference Weil element commutes with the full reference Deligne image. Thus \((j,p(q'))(q')^{-1}\in J\) is the required simultaneous conjugator. Apply Theorem~\ref{thm:comparison} to the \(J\)-valued difference cocycle for the final assertion.
\end{proof}

The argument assumes all the indicated twists. It leaves open the size of a sufficient testing family in this setting. The final step uses ellipticity and metacyclicity. The example of \cite{CG} explains the importance of restricting the Weil action.

\paragraph{A distinguishing representation for the odd unitary example.} At \(k=\mathbb Q_{13}\) in Section~\ref{sec:diagram}, use the reference quotient \(Q=\langle t,F\rangle\) of order fourteen. On \(\widehat J\rtimes\langle t\rangle=\mathrm{SL}_{3d}\times C_7\) take the tensor of its defining representation and the character \(t\mapsto\zeta\). Induce to \(\widehat J\rtimes Q\). This is irreducible: on the normal index-two subgroup its two constituents are inequivalent (their central \(C_7\)-characters are inverse), interchanged by \(F\). On the two inertial images its traces differ by
\[
 d(\zeta-\zeta^{-1})
 \big((\zeta+\zeta^2+\zeta^4)-(\zeta^6+\zeta^5+\zeta^3)\big)\ne0 .
\]
Indeed \(1+X+\cdots+X^6\) cannot divide the signed difference of those two polynomials. Thus the composed Weil--Deligne representations differ, and the multiplicity-at-a-real-pole test gives a distinguishing original-field twist. There is no contradiction with equality of all tests of the untagged finite diagram form. In particular this application neither duplicates a counterexample for the Weil form nor settles the full generic converse conjecture, even for nonsplit groups.

\section*{Computational supplement and authorship}
The \href{https://github.com/u5n/metacyclic-weil-comparison/tree/v1.0.0}{supplement to version 1.0.0}
contains the orbit inputs, integral root data, and Python programs.
Run \texttt{python checks/replay.py} with SymPy 1.14 to recompute the two derived tables and compare all 152 rows. The program \texttt{checks/fresh\_lt.py} separately checks the input transcription against the specified edition of \cite{LT}. These calculations verify finite steps. The structural and analytic arguments are given in the text.

Haozun Huang directed the project and is the author of this preprint. OpenAI GPT models and Codex were used extensively to develop the arguments, draft and edit the manuscript, search the literature, and write and run the verification programs. The text is primarily AI-generated. At submission no part of the proof had been checked and understood by a human. The article and its original exposition are distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}